\documentclass[11pt,a4paper]{article}
\usepackage{iftex}\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[scaled=.9]{helvet}
\usepackage{microtype}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{titlesec,fancyhdr,needspace}
\usepackage{xcolor,tikz}
\usepackage[colorlinks=true,urlcolor=tealpaper,linkcolor=tealpaper]{hyperref}
\definecolor{ink}{HTML}{192F39}
\definecolor{tealpaper}{HTML}{00695E}
\definecolor{copper}{HTML}{A03E17}
\hypersetup{pdftitle={Membership vectors of regular polygons with several side counts},
  pdfauthor={Joshua Wicoff},
  pdfsubject={Open Inquiry, preprint v1.0, 26 December 2026. Research directed by Joshua Wicoff with OpenAI GPT models.},pdfdisplaydoctitle=true}
\newcommand{\study}{https://joshuawicoff.com/polygon-membership/}
\fancypagestyle{opening}{\fancyhead{}}
\titleformat{\section}{\sffamily\bfseries\color{ink}\fontsize{16}{19}\selectfont}{}{0pt}{}
\titleformat{\subsection}{\sffamily\bfseries\color{tealpaper}\fontsize{12}{14}\selectfont}{}{0pt}{}
\titlespacing*{\section}{0pt}{14pt plus 2pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{3pt}
\newcommand{\lead}[1]{\textbf{\color{ink}#1}}
\newcommand{\paperfigure}[3]{%
  \par\smallskip\noindent\begin{minipage}{\linewidth}
  \centering #2\par\vspace{2pt}
  \begin{minipage}{.91\linewidth}
  \small\color{ink}\textsf{\textbf{Figure #1.}}\enspace #3
  \end{minipage}\end{minipage}\par\smallskip}
\newcommand{\bibitemline}[4]{\par\begingroup\small\hangindent=1.9em\hangafter=1%
  \makebox[1.9em][l]{\textcolor{tealpaper}{\textsf{[#1]}}}#2 \emph{#3} #4\par\endgroup}
\begin{document}
\color{black!93}
\thispagestyle{opening}
\pdfbookmark[0]{Membership vectors of regular polygons with several side counts}{paper}
{\sffamily\bfseries\fontsize{25}{28}\selectfont\color{ink}
 Membership vectors of regular polygons\\with several side counts\par}
\vspace{3pt}
{\sffamily\large\color{tealpaper}Joshua Wicoff, Independent Researcher\enspace{\small\textperiodcentered\enspace Research direction}\hfill{\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}\par}
{\small\sffamily\color{ink!80}Preprint v1.0\enspace\textperiodcentered\enspace 26 December 2026\enspace\textperiodcentered\enspace AI-assisted mathematics and writing\par}
\vspace{4pt}
{\color{tealpaper}\hrule height 1.05pt}
\vspace{6pt}

\lead{Abstract.} Fix $n$ labelled regular convex polygons in the plane. How many different lists of containing polygons occur away from their boundaries? Each list counts once, even if it occurs in disconnected regions. With at most $s$ freely chosen side counts and at most $K$ sides per polygon, the maximum has order $n^2\min(K,n^s)$ for fixed $s$. The upper bound allows arbitrary positive inradii. Unit inradii suffice for the lower bounds. For every $n$, one can realize at least $n^4/64$ vectors with at most two freely chosen counts and no cap. The upper proof uses first contact under a common rotation within one band of radii. The lower proof reads digits from directions and varies two ranks near each direction.

\section*{1\quad The bounds}
\pdfbookmark[1]{1. The bounds}{section1}

Let $n\ge1$ be an integer. Label $i$ has a centre $c_i$ in the plane, an inradius $r_i>0$, an integer $k_i\ge3$ and an arbitrary orientation. These data define a regular convex polygon $A_i$ and are fixed before the point varies. For a point $x$ off the union of all boundaries, its mask is the vector of indicators of membership in the interiors. We write $W$ for the number of distinct masks in the entire plane. A disconnected realization counts once. Complementing every bit preserves $W$, so in the proofs a positive bit means exterior.

Group the labels by equality of $k_i$. For the $t$ nonempty classes write $b=(b_1,\ldots,b_t)$ for their sizes, in any order, and put
\[
 n=\sum_{j=1}^t b_j,\qquad
 D=\sum_{j=1}^t\max(b_j-2,0),\qquad
 P=\prod_{j=1}^t(2b_j),\qquad L=\prod_{j=1}^t b_j .
\]

Let $G(b,K)$ be the maximum of $W$ with these exact multiplicities. Choose the $t$ distinct integers freely in $[3,K]$, so a real cap requires $K\ge t+2$. Write $F_s(n,K)$ for the maximum with at most $s$ counts, for integers $s\ge1$ and real $K\ge3$. Omit $K$ when uncapped. A superscript $=$ means all inradii are one. A common dilation gives the same maximum at any common positive inradius. Every maximum exists since the possible values of $W$ are integers between one and $2^n$.

\Needspace{6\baselineskip}
\lead{Theorem 1 (arbitrary inradii and prescribed multiplicities).} For every fixed arrangement, even with prescribed numerical side counts,
\[
 W\le\min\left\{2^n,\ P(1+56D)^2,\
          1+n+2\sum_{i<j}\min(k_i,k_j)\right\}. \tag{1}
\]

For every nonempty list of positive integer multiplicities, with free choice of the distinct counts,
\[
 \frac{P(1+D)^2}{3600}\le G^{=}(b)\le G(b)\le P(1+56D)^2 . \tag{2}
\]

These constants are absolute. For each fixed $t$ and every feasible cap,
\[
 G^{=}(b,K)\asymp_t G(b,K)\asymp_t n^2\min(K,L). \tag{3}
\]

Here and below a subscript on an order comparison allows dependence only on that subscript. No estimate requires a bound on the ratio of the largest inradius to the smallest.

\Needspace{6\baselineskip}
\lead{Corollary 2 (at most $s$ counts).} Uniformly in $n$ and $K$ for fixed $s$,
\[
\begin{aligned}
 F_s^{=}(n,K)&\asymp_s F_s(n,K)\asymp_s n^2\min(K,n^s),\\
 F_s^{=}(n)&\asymp_s F_s(n)\asymp_s n^{s+2}.
\end{aligned} \tag{4}
\]

One count gives cubic growth and two give quartic growth. For all $n\ge1$, $F_2(n)\ge F_2^{=}(n)\ge n^4/64$. The coefficient is a lower guarantee. Its optimality remains open. A budget of $n^2/4$ sides per polygon suffices for $n\ge4$, using separate cases below eight in Section 6. By (1), any fixed positive fraction of quartic growth requires a maximum side count of order at least $n^2$.

The freedom to choose the integers is essential. A fixed finite menu gives only a quadratic upper bound as $n$ grows. Even with two available counts the theorem does not promise quartic growth for every pair. Nor does a lower bound on a maximum apply to every prescribed list of inradii.

\subsection*{Relation to earlier bounds}

This is a strict version of a dual shatter count. Pach and Pálvölgyi \href{https://arxiv.org/pdf/1310.6900}{[1, \S\,8]} give the characteristic-vector definition and recall Grünbaum's quadratic bound for positive homothets of a fixed planar convex set. Those copies have a common orientation. The primal problem varies one polygon on a fixed sample of points. Here the polygons stay fixed. Requiring every mask would impose independence, and requiring each realization also to be connected leads to Venn diagrams \href{https://arxiv.org/abs/cs/0512001v1}{[2]}. The related term ``atomic component'' can denote a whole Boolean constituent \href{https://rmi.tsu.ge/proceedings/volumes/pdf/r146-1.pdf}{[3]}, with different boundary conventions.

Bukh and Jeffs \href{https://arxiv.org/pdf/2207.06290}{[4, Theorem 2]} imply $W\le8n\sum_i k_i$, since closing the polygons preserves all strict masks in the closed code. This already gives the order of the cap-dependent upper estimate. The elementary crossing argument below gives the last term of (1). The finite-sample separable-island bound of Díaz-Báñez and coauthors \href{https://arxiv.org/abs/1211.2020v2}{[5, Lemma 6]} also depends on the side limit. None of these comparisons supplies a bound uniform in the numerical counts for independently rotated copies.

\lead{Proof outline.} Each class with at least three labels will cost at most twice its size in choices. After the choices, all classes share two real coordinates, so there is only one planar component count. To obtain a matching lower bound under a cap, we construct the directions and the two ranks directly with equal inradii. For the absolute constant in (2) we also vary the lengths of two circular intervals and transfer a finite set of strict tests to polygons.

\section*{2\quad Directions on two annuli}
\pdfbookmark[1]{2. Directions on two annuli}{section2}

Write $J$ for positive rotation through a right angle. Within a class let $k$ be the number of sides, $\alpha=\pi/k$ and $S=\sec\alpha$. The grid of $k$ outward unit normals has pitch $2\alpha$. For a label with grid $\mathcal N$, centre $c$ and inradius $r$, its signed test is
\[
 g(x)=\max_{v\in\mathcal N}(x-c)\cdot v-r .
\]

A nearest normal in angle maximizes the projection. Call the label active at $x$ when $r<|x-c|<rS$. Below the inner radius the point stays inside under every rotation, and above the outer radius it stays outside. The two circles will be avoided at selected witnesses. To control possible zeros between them we use the \lead{closed} annuli.

Consider an anchor and a neighbour of inradii $r,R$. Let $d$ be the distance between centres. Over their whole closed overlap let $a,b$ be the respective distances from the point to the two centres. Thus $r\le a\le rS$ and $R\le b\le RS$. An empty overlap needs no candidates. We bound the span of unsigned angles in $[0,\pi]$ even if the overlap is disconnected or consists of a single point.

Use $\operatorname{osc}$ for the supremum minus the infimum. Subtracting values at two points shows that if $|N/M|\le1$ and $M\ge M_0>0$, then
\[
 \operatorname{osc}(N/M)\le
       \frac{\operatorname{osc}N+\operatorname{osc}M}{M_0}.
\]

An angular span $w$ costs at least $1-\cos w\ge2w^2/\pi^2$ in cosine oscillation. Indeed the difference of endpoint cosines is twice the sine of the midpoint times $\sin(w/2)$, and the first sine is at least the second.

\subsection*{Lemma 3. Relative directions under a common rotation}

Suppose $1/2\le r/R\le2$. Rotate both grids by the same angle. At a contact of the anchor, specify the sign of the deviation of its touching normal from its radial direction, allowing either sign at zero. A list of at most \lead{six} rotations, fixed before choosing the point, then contains the offsets from that normal to every maximizing normal of the neighbour throughout the overlap.

\lead{Proof.} The unsigned angle $\omega$ between the two radial vectors satisfies
\[
 \cos\omega=\frac{a^2+b^2-d^2}{2ab},\qquad
 \operatorname{osc}\cos\omega
 \le\frac{(r+R)^2}{2rR}\tan^2\alpha
 \le\frac94\tan^2\alpha .
\]

The numerator varies by at most $(r^2+R^2)\tan^2\alpha$ and the denominator by at most $2rR\tan^2\alpha$. For $k\ge7$ we have $\cos\alpha\ge\sqrt3/2$. Also $\sin(3\alpha/2)-\sin\alpha\ge(\alpha/2)\cos(3\alpha/2)\ge\sin\alpha/4$. Hence
\[
 \tfrac94\tan^2\alpha\le3\sin^2\alpha
 <\tfrac{25}{8}\sin^2\alpha\le1-\cos(3\alpha).
\]

The unsigned span is strictly below $3\alpha$. Lift its enclosing interval and its negative to the real line. To each add the neighbour's angular error in $[-\alpha,\alpha]$ and subtract the anchor's error in either $[0,\alpha]$ or $[-\alpha,0]$, as specified. Each resulting interval has length strictly below $6\alpha$. The relative grid is the difference of the initial normal angles plus multiples of $2\alpha$. At most three grid points lie in each closed interval. Keep their union modulo a turn, including the endpoints. For $k\le6$ retain the entire grid. Thus no choice of branch per neighbour is needed.

\subsection*{Lemma 4. Absolute directions for a larger fixed polygon}

Suppose $R>r$ and put $\delta=1-r/R$. When the neighbour stays fixed, a list of at most $8/\sqrt\delta$ of its absolute normals contains every maximizer on the overlap.

\lead{Proof.} If $k\sqrt\delta\le8$, take the full grid. Otherwise $k\ge9$ and
\[
 S-1\le\alpha^2<\delta/6,\qquad d\ge R-rS>5\delta R/6 .
\]

Here $1-\cos\alpha\le\alpha^2/2$ and $\pi^2/64<1/6$. Measure the unsigned angle $\beta$ at the larger centre from its ray toward the smaller centre. Then
\[
\begin{aligned}
 \cos\beta&=\frac{d^2+b^2-a^2}{2db},\\
 \operatorname{osc}\cos\beta
 &\le\frac{(r^2+R^2)\tan^2\alpha}{2dR}+S-1\\
 &\le(8/5+\delta)\alpha^2/\delta
 <3\alpha^2/\delta .
\end{aligned}
\]

We used $\tan^2\alpha\le4\alpha^2/3$. Thus the unsigned span is at most $\pi\sqrt{3/2}\,\alpha/\sqrt\delta$. Take both signed intervals and extend each by $\alpha$ at both ends. An interval of length $w$ has at most $1+w/(2\alpha)$ grid points. The total is at most $4+\pi\sqrt{3/2}/\sqrt\delta\le8/\sqrt\delta$. This estimate controls the view from the larger centre even when the relative direction varies widely.

\section*{3\quad A common cut and a first contact}
\pdfbookmark[1]{3. A common cut and a first contact}{section3}

\subsection*{One partition for the entire class}

For each class of size $b\ge3$, partition its labels in increasing order of radius into bands with largest-to-smallest ratio at most two. Only one band will rotate in any record. A moving neighbour will cost at most six degree-four factors, and a larger fixed neighbour will cost one line for each normal in Lemma 4. A fixed cut may separate nearly equal radii, so we must bound the \lead{sum} of line counts for all larger bands.

For $b\ge4$ suppose $q$ radii remain, with minimum $m$. Choose $T$ in $[m,2m]$ and put all remaining radii at most $T$ in the next band. For any anchor of radius $r\le T$ in this band and any later radius $R>T$, Lemma 4 costs at most $8/\sqrt{1-T/R}$ by monotonicity. Allow 24 degrees per neighbour before charging the excess
\[
 E(T)=\sum_{R>T}\left(\frac{8}{\sqrt{1-T/R}}-24\right)_+,\qquad y_+=\max(y,0).
\]

Each occurrence is counted. For a uniform cut on this interval, a minimum radius costs zero excess. For $m<R\le2m$, substitute $u=1-T/R$ on $T<R$. The expected excess of this occurrence is at most
\[
 \frac Rm\int_0^{1/9}(8u^{-1/2}-24)\,du
 =\frac{8R}{3m}\le\frac{16}3 .
\]

For $R>2m$ compare pointwise to $R=2m$ except at the right endpoint. Thus there is a cut with $E(T)\le16(q-1)/3$. One may minimize over observed radii up to $2m$, since the function is nondecreasing between its drops. Keep ties together and repeat until finished. This chooses a single partition before any point is encoded. The same inequality serves \lead{every} prospective anchor in the selected band. Later cuts do not enter the cost of its record.

For $b=3$ split at each successive radius ratio strictly greater than $\sqrt2$. Two successive steps within a band have product at most two. Across bands Lemma 4 costs at most $8/\sqrt{1-1/\sqrt2}<15$, so no excess is needed. This separate estimate will give the stated constant for triples.

\subsection*{Choosing witnesses}

Retain one strict point per old mask. Their minimum absolute test value over all labels is positive. Translating a centre changes the corresponding test by at most the translation length. Small independent translations therefore separate all centres, including duplicates, while preserving every retained mask. The perturbed arrangement may acquire more masks, which is harmless for an upper bound.

Each strict realization is open. Once the bands and the finite lists for all possible records have been formed, reselect one point per mask off every radial circle and every polynomial zero set described below for every record. The lists use only the arrangement, the candidate anchor and one sign. We verify below that no factor is identically zero. A finite union of such zero sets has empty interior, so this order of choice is legitimate.

\subsection*{Recording the event}

Temporarily omit classes of size one or two. In each remaining class choose the lowest band containing an active label, when there is one. Hold the point fixed and rotate just this band positively about the respective centres, by a common angle. Over a pitch the maximum projection of an active label at distance $\rho$ ranges from $\rho\cos\alpha$ to $\rho$, strictly bracketing its inradius. There are finitely many boundary events, none initially. Stop at the first one.

Choose a touching label $a$ as anchor. Its normal is unique, since a vertex would put the witness on the circumcircle. With $w=x-c_a$ and $r=r_a$, the equation $w\cdot\nu=r$ gives
\[
 \nu=\frac{rw+\sigma\sqrt{|w|^2-r^2}\,Jw}{|w|^2},
 \qquad w\cdot J\nu=-\sigma\sqrt{|w|^2-r^2},\qquad \sigma\in\{-1,1\}.
 \tag{5}
\]

The derivative in (5) shows that the anchor was exterior just before contact, hence initially, exactly for $\sigma=+1$. Record $(a,\sigma)$. If no label is active, reuse one fixed pair as a dummy. Its anchor is then inactive. The $2b$ choices already identify the band. Rotation serves only to encode an original mask.

\section*{4\quad Decoding on connected components}
\pdfbookmark[1]{4. Decoding on connected components}{section4}

\subsection*{The curves for a record}

For $(a,\sigma)$ retain both circles of the anchor and the circumcircle of every other label. Use their squared-distance equations. A lower band needs no further test. For a label in a higher band retain the fixed supporting lines given by Lemma 4. For a moving neighbour $i$ of inradius $R$, and each relative rotation $Q$ from Lemma 3, set $v=Q^{-1}(x-c_i)$ and retain
\[
 H_{aiQ}(x)=|Rw-rv|^2-\det(w,v)^2 . \tag{6}
\]

If $w\cdot\nu=r$ and $v\cdot\nu=R$, write $w=r\nu+uJ\nu$ and $v=R\nu+zJ\nu$. Both squared quantities in (6) equal $(Ru-rz)^2$, including when the vectors are parallel. Only necessity is required. This polynomial has degree at most four and at $x=c_a$ equals $r^2|c_a-c_i|^2>0$. This is why separating the centres was convenient. The circles and lines also have nonzero defining polynomials.

A simultaneous moving contact lies in the closed overlap, so it has a listed offset and forces (6) to vanish. The witness choice excludes it.

\subsection*{Lemma 5. A record determines the recorded bits on each component}

Fix one record per retained class. Multiply all their factors in the same two coordinates, obtaining a nonzero polynomial $F$. Within one connected component of $F\ne0$, any two witnesses assigned this tuple have identical bits on the retained classes.

\lead{Proof.} The anchor's radial status is constant by its two circles. If inactive, each assigned witness for that class used the dummy. All labels there are inactive at those witnesses, so the outer circles alone decide their bits. If active, the anchor bit is fixed by (5). Every lower band is inactive at the assigned witnesses and its outer circles again decide the bits. No inactivity condition is imposed between those witnesses.

On the active branch (5) is a single continuous vector on the whole component. The ordered frame $(\nu,J\nu)$ determines the moving grids without choosing an unwrapped angle or a facet index, even around a loop. For each moving neighbour maximize its projection over \lead{all} its grid rotations of $\nu$ and subtract its inradius. This is a continuous function of the point, including at a change of maximizer. Any zero would put the neighbour on its boundary and in its closed annulus. Lemma 3 would then supply a maximizing offset forcing a retained factor (6) to vanish. For a higher band the same argument uses its full fixed grid and Lemma 4, forcing a retained line to vanish.

These signs are constant and equal the original bits at assigned points, since no other moving label has touched through the anchor event. The choice of first band or first contact need not vary continuously.

\newpage

\lead{Ties.} If one allows a simultaneous event, take the negative derivative sign separately for each touching label on the same earlier side. For unit squares rotating to axis normals, radial vectors $(1,1/2)$ and $(1,-1/2)$ give opposite derivatives at contact. Starting just before this common event makes it the first for both. A uniform bit at equality would be wrong.

\subsection*{Why the signs of the retained factors do not suffice}

Use squares $A,B,C$ with centres $(0,0),(1/4,0),(0,5)$ and inradii $1,1,1/4$. Give the first two initial normal $(15/17,8/17)$ and take $C$ axis-parallel. At $x_+=(0,5/4)$ and $x_-=(0,-5/4)$, $C$ is inactive in a lower band. Rotate $A,B$ forward until the first normal is $(4/5,3/5)$. The maximum for $A$ falls from $75/68$ to one. At both witnesses its first contact has $\sigma=+1$.

The initial maxima for $B$ are $83/68$ above and $67/68$ below. When the first normal makes angle $\theta$ the projections $(5\cos\theta\pm\sin\theta)/4$ decrease to $23/20$ and $17/20$. The other projection in absolute value is at most $(5\sin\theta+\cos\theta)/4\le19/20$. Thus $B$ never touches. At the lower point the last maximum is $19/20$, because the maximizing facet changes. The initial masks differ.

The circle signs agree. At the upper and lower witnesses respectively, the four values of $256H_{ABQ}$ in quarter-turn order starting at the identity are
\[
 (-9,31,1591,351),\qquad (-9,351,1591,31).
\]

All signs agree, but $H_{ABI}=(1-y^2)/16$ is negative on two separated half-planes. A connected subset on which it stays negative cannot join the witnesses. The obstruction is specific to the reduced family. One could retain extra signs before eliminating the square root in (5).

\paperfigure{1}{%
\begin{tikzpicture}[x=1.00cm,y=1.00cm,font=\sffamily\small,line cap=round]
\begin{scope}[shift={(0,0)}]
 \node[text=ink,font=\sffamily\bfseries\small] at (0.1,1.83) {Initial squares};
 \draw[tealpaper,fill=tealpaper!7,line width=0.9pt,rotate=28.0724869359] (-1,-1) rectangle (1,1);
 \begin{scope}[shift={(0.25,0)}]
  \draw[copper,fill=copper!8,fill opacity=.46,line width=.9pt,rotate=28.0724869359] (-1,-1) rectangle (1,1);
 \end{scope}
 \fill[tealpaper] (0,0) circle (1.4pt) node[below left=1pt] {$A$};
 \fill[copper] (.25,0) circle (1.4pt) node[below right=1pt] {$B$};
 \foreach \h/\t/\bits in {1.25/+/{(1,1)},-1.25/-/{(1,0)}} {
   \fill[ink] (0,\h) circle (1.45pt);
   \draw[ink!60,thin] (0,\h) -- (-1.46,\h);
   \node[anchor=east,inner sep=1pt,text=ink] at (-1.49,\h) {$x_{\t}$};
   \node[anchor=west,text=ink] at (1.3,\h) {$\bits$};
 }
\end{scope}
\draw[ink!15] (2.66,-1.51)--(2.66,1.94);
\begin{scope}[shift={(4.61,0)}]
 \node[text=ink,font=\sffamily\bfseries\small] at (0,1.83) {Detail at $x_-$};
 \begin{scope}
  \clip (-1.60,-1.51) rectangle (1.60,1.50);
  \fill[copper!6] (-1.7,-1.646666667)--(1.7,.166666667)--(1.7,1.9)--(-1.7,1.9)--cycle;
  \fill[tealpaper!12] (-1.7,-.046666667)--(1.7,1.766666667)--(1.7,1.9)--(-1.7,1.9)--cycle;
  \draw[copper,line width=.9pt] (-1.7,-1.646666667)--(1.7,.166666667);
  \draw[tealpaper,line width=.9pt] (-1.7,-.046666667)--(1.7,1.766666667);
  \fill[ink] (0,-.54) circle (1.45pt) node[above left=1pt] {$x_-$};
  \node[text=tealpaper] at (-.89,.79) {$A$};
  \node[text=copper] at (.96,.39) {$B$};
 \end{scope}
 \draw[ink!24,thin] (-1.60,-1.51) rectangle (1.60,1.50);
\end{scope}
\draw[ink!15] (6.56,-1.51)--(6.56,1.94);
\begin{scope}[shift={(9.20,0)}]
 \node[text=ink,font=\sffamily\bfseries\small] at (0,1.83) {Sign of $H_{ABI}$};
 \fill[tealpaper!12] (-2.35,1) rectangle (2.35,1.52);
 \fill[tealpaper!12] (-2.35,-1) rectangle (2.35,-1.52);
 \foreach \h/\t in {1/+, -1/-} {
  \draw[tealpaper,thick] (-2.35,\h)--(2.35,\h);
  \node[tealpaper,anchor=west] at (-2.26,1.26*\h) {$H<0$};
  \fill[ink] (0,1.25*\h) circle (1.45pt) node[right=2pt] {$x_{\t}$};
 }
 \node[ink!85] at (0,0) {$H>0$};
 \node[anchor=north east,text=ink!80] at (2.34,.96) {$y=1$};
 \node[anchor=south east,text=ink!80] at (2.34,-.96) {$y=-1$};
\end{scope}
\end{tikzpicture}%
}{The exterior bits of $A,B$ at the two points. The detail, enlarged twelvefold, shows $x_-$ inside $B$ by $1/68$. The lines $y=\pm1$ separate the two parts of $H_{ABI}<0$. Square $C$ lies outside the view.}

\section*{5\quad Counting components and faces}
\pdfbookmark[1]{5. Counting components and faces}{section5}

\subsection*{The degree in one plane}

For one recorded class the anchor circles cost four degrees and the other circles cost $2(b-1)$. If $q$ labels were still present when its band was cut, at most $q-1$ neighbours need anything further. Each moving neighbour costs at most $6\cdot4=24$ degrees. All higher neighbours together cost at most 24 each plus the single excess of Section 3. In particular,
\[
\begin{aligned}
 b=3 &\qquad 4+2\cdot2+24\cdot2=56,\\
 b=4 &\qquad 4+2\cdot3+24\cdot3+16=98\le112,\\
 b\ge4 &\qquad 4+2(b-1)+(24+16/3)(q-1)\le56(b-2).
\end{aligned}
\]

The last inequality follows from $q\le b$, the value at four and slope $94/3<56$. Consequently $d=\deg F\le56D$ for the whole tuple. We add degrees before counting components, since there is only one point of the plane.

\subsection*{A planar estimate with an explicit constant}

A nonzero real polynomial $F$ of degree $d$ has at most $(d+1)^2$ complementary components. A nonzero constant is immediate. Otherwise, in coordinates $X,Y$, maximize on each component the function
\[
 |F(X,Y)|\exp(-X^2-Y^2+\lambda Y).
\]

It tends to zero at infinity and vanishes on the finite boundary. The positive superlevel set through any point, restricted to the closure of the component, is compact and misses the boundary. Thus a maximum occurs in the component. The critical equations there are
\[
 A=F_X-2XF=0,\qquad B_\lambda=F_Y+(\lambda-2Y)F=0.
\]

The leading part of $A$ is $-2X$ times that of $F$, so its degree is $d+1$. Remove from $A$ every complex irreducible factor dividing $F$, to its full multiplicity in $A$. This changes no solution off $F=0$. Each remaining factor divides $B_\lambda$ for at most one real $\lambda$, by subtracting two putative equations. Choose one real tilt avoiding all these finitely many exceptions.

The resulting pair is coprime over the complex numbers. A constant first equation has no root. Otherwise planar Bézout \href{https://www.cs.tau.ac.il/~michas/socg61-Sharir.pdf}{[6, Theorem 2.3]} bounds the number of real common zeros by the product of the degrees, at most $(d+1)^2$. The first polynomial can be taken real by removing conjugate factors together. Different components have disjoint sets of maximizing points. No squarefreeness of $F$ is needed. At zero tilt the example $F=X^2+Y^2-1$ has a whole critical circle $X^2+Y^2=2$ off the curve, so the generic choice matters.

By Lemma 5 a fixed tuple now gives at most $(1+56D)^2$ restricted masks. Multiply by at most $2b$ choices per recorded class. Each omitted class has $2^b=2b$ possible completions. An empty product of factors gives one component. This proves the middle term of (1).

\subsection*{The side-dependent estimate}

Again preserve the finite strict witnesses, now translating the polygons into general position. Coincident side lines, incidences of a vertex with a different polygon's side line, and common crossings of three boundaries are excluded by avoiding finitely many proper incidence conditions. For example, once two nonparallel sides meet, the third polygon can move independently off the intersection. Parallel lines may remain parallel.

A side segment crosses another convex boundary at most twice. Charging to the polygon with fewer sides gives $2\min(k_i,k_j)$ per pair, the elementary argument credited to Grünbaum in \href{https://arxiv.org/abs/cs/0512001v1}{[2, Lemma 1.1]}. We need no common interior. Inserting an uncut Jordan boundary adds at most one face. With $h>0$ crossings it adds at most $h$, one per successive arc. Each face has a constant mask. Starting with one face and allowing the trivial Boolean bound proves (1), in particular
\[
 W\le 1+n+Kn(n-1).
\]

For $t\le s$ we have $P\le(2n)^s$ and $D\le n$. For prescribed multiplicities $P=2^tL$. These observations give the upper sides of (3) and (4).

\section*{6\quad A finite construction with unit inradii}
\pdfbookmark[1]{6. A finite construction with unit inradii}{section6}

Write $e(t)=(\cos 2\pi t,\sin 2\pi t)$ in turns. A grid of size $\kappa$ and phase $\beta$ has normals $e((j+\beta)/\kappa)$ for $0\le j<\kappa$. For a real number $u$, let $\|u\|$ denote distance to the nearest integer and $\{u\}$ its fractional part.

\Needspace{6\baselineskip}
\lead{Lemma 6 (directions and ranks).} Choose even integers $H_1\ge4$ and $H_j\ge2$ for $2\le j\le t$, and an integer $m\ge0$. Put
\[
 N_j=\prod_{i<j}H_i,\qquad k=\prod_{j=1}^t H_j .
\]

One arrangement of unit-inradius polygons realizes at least $k(m+1)^2$ strict masks. It uses $H_1/2+2m$ labels of count $k$, and $H_j/2$ labels of count $k-N_j$ for each $j\ge2$. These $t$ counts are distinct and none is below four.

\lead{Idea.} At $k$ equally spaced directions, a grid of $k-N$ normals runs backwards by $N$ phases per turn relative to a grid of $k$. Its test is almost a half-turn test. The difference in width is smaller than the distance of a sampled phase to the nearest endpoint. This permits equal inradii for all the digits. Small translations then separate two sets of parallel rank thresholds near each sampled direction.

\subsection*{Reading the digits}

For $0\le q<k$ set
\[
 t(q)=\frac{q+1/2}{k},\quad p(q)=e(t(q)),\quad
 \gamma=\frac{\pi}{2k},\quad a=\cos\gamma,\quad f=\sin\gamma,\quad
 \rho=1/a .
\]

Begin at $\rho p(q)$. At position $j$, write $H=H_j$ and $N=N_j$. Label $\ell$ for $0\le\ell<H/2$ should be exterior exactly when
\[
 0<\{Nt(q)-\ell/H\}<1/2 . \tag{7}
\]

Neither endpoint occurs, since $NH$ divides $k$ and $H$ is even. If $i=\lfloor H\{Nt(q)\}\rfloor$ and $h=H/2$, the exterior labels are $0$ through $i$ when $i<h$, and $i-h+1$ through $h-1$ otherwise, ending with the empty set. These $H$ sets are distinct. The digits identify the nested subdivisions of the unit interval into $k$ equal parts, hence recover $q$.

\lead{First digit.} Let $d=\sin(2\gamma)$ and $u=e(\ell/H_1+1/4)$. Use a $k$-gon of phase zero centred at $-du$. Then $u\cdot p(q)$ has the sign required by (7) and magnitude at least $d$, since its two zeros are on the mesh of multiples of $1/k$. We have
\[
 \tan^2\gamma=\frac{d^2}{4a^4}\le d^2/2,\qquad
 \tan^2(2\gamma)\le2d^2 .
\]

Indeed $\gamma\le\pi/8$. In the negative case $|\rho p(q)+du|^2\le1-d^2/2$ and in the positive case it is at least $1+3d^2\ge\sec^2(2\gamma)+d^2$. Comparing respectively with the incircle and circumcircle gives radial clearance at least $d^2/4\ge1/k^2$. In the second comparison the sum of the two radii is below four.

\lead{Later digits.} Use a polygon centred at zero with $\kappa=k-N$ sides and phase $\beta=1/4-\ell/H$. Here $4\le N\le k/2$, and the prefixes $N$ strictly increase. At the sampled point the angular distance to a nearest normal is $A=2\pi d(q)/\kappa$, where
\[
 d(q)=\|\kappa t(q)-\beta\|=\|Nt(q)-\ell/H-1/4\|.
\]

The target test (7) is $d(q)<1/4$. The actual test $\rho\cos A>1$ is $d(q)<\kappa/(4k)=1/4-N/(4k)$. In the phase coordinate $Nt(q)$ the two target endpoints $\ell/H$ and $\ell/H+1/2$ lie on the mesh of spacing $N/k$. Each sample lies halfway between consecutive mesh points. Consequently
\[
 |d(q)-1/4|\ge N/(2k),\qquad
 |A-\gamma|\ge\frac{\pi N}{2k\kappa}.
\]

Thus the two tests agree. Since $A\le\pi/\kappa$ and $\kappa\ge4$, the sine chord bound applied to the cosine difference gives strict clearance
\[
 |\rho\cos A-1|\ge
 \frac{2(A+\gamma)|A-\gamma|}{\pi^2}
 \ge\frac{N}{2k^2\kappa}\ge\frac{2}{k^3}. \tag{8}
\]

For a final digit $j=t\ge2$ of base two, $N=k/2$ and $\ell=0$. Here $d(q)$ is zero or $1/2$, with cutoff $1/8$. The tie between two nearest normals in the latter case is strictly inside.

\subsection*{Two ranks at every direction}

Use two groups of $m$ more $k$-gons, of phases $1/4$ and $3/4$. In both groups put the centre of label $i$ at $i\tau E$, where
\[
 E=(1,0),\qquad \tau=\frac{1}{8k^4(m+1)},\qquad 1\le i\le m .
\]

Before these translations the maximizing normals at $\rho p(q)$ are $v_-=a p(q)-fJp(q)$ and $v_+=a p(q)+fJp(q)$. Their projections equal one. Their gap over the next facet equals $\rho(\cos\gamma-\cos(3\gamma))=4f^2$. Write $c_-=E\cdot v_-$ and $c_+=E\cdot v_+$. Both have magnitude at least $f$. Indeed the angles are odd multiples of $\gamma$, while a vertical direction is an even multiple because $k$ is even.

For any ranks $u,v$ in $\{0,\ldots,m\}$ define
\[
 \begin{aligned}
 A_-&=(u+1/2)\tau c_-,\qquad A_+=(v+1/2)\tau c_+,\\
 x&=\rho p(q)+\frac{A_-+A_+}{2a}p(q)
             +\frac{A_+-A_-}{2f}Jp(q) .
 \end{aligned} \tag{9}
\]

These are precisely the two desired projection changes. Since $a\ge f\ge1/k$, the sum of the squares of the last two coefficients in (9) is at most $(A_-^2+A_+^2)/(2f^2)$. Hence $|x-\rho p(q)|\le\tau(m+1)/f\le1/(8k^3)$. This preserves all digit decisions by (8) and the first-digit radial estimate. For a rank label the relative displacement including its centre is at most $1/(4k^3)$. Twice this is below $4f^2$, so the same facet uniquely maximizes.

The actual violations are $\tau c_-(u+1/2-i)$ and $\tau c_+(v+1/2-i)$. They are nonzero with magnitude at least $1/(16k^5(m+1))$. A negative coefficient reverses the order of the rank. For a given $q$ the order is fixed, so each group still gives $m+1$ strings. Different $q$ are already distinguished by the digits. This proves Lemma 6, including empty rank groups. Spare labels can be placed far from all the finitely many witnesses with any required existing counts.

\lead{Example.} With bases four and four and $m=2$, six regular 16-gons and two regular 12-gons give at least 144 masks. For $q=6$ the digits are 1 and 2. The first pair of digit labels are both exterior. In the second pair the distances $d(q)$ are $3/8$ and $1/8$, on opposite sides of the actual threshold $3/16$. Both rank coefficients are negative in this direction, so increasing a rank shortens its exterior suffix.

\paperfigure{2}{%
\begin{tikzpicture}[x=9.9cm,y=1cm,font=\sffamily\small,line cap=round]
\foreach \s/\lbl in {.125/{1/8},.375/{3/8},.625/{5/8},.875/{7/8}} {
  \draw[ink!22,dashed] (\s,-.20)--(\s,1.64);
  \node[anchor=south,ink] at (\s,1.68) {$\lbl$};
}
\node[anchor=east,ink!80,font=\sffamily\footnotesize] at (-.025,1.90) {Sample phase};
\foreach \h/\off/\i in {1.18/0/0,.16/.25/1} {
 \draw[ink!24] (0,\h)--(1,\h);
 \draw[ink!24] (0,\h+.34)--(1,\h+.34);
 \draw[copper,line width=1.05pt] (\off,\h+.34)--(\off+.5,\h+.34);
 \draw[tealpaper,line width=1.05pt] (\off+.0625,\h)--(\off+.4375,\h);
 \foreach \u in {0,.5} \draw[copper,fill=white] (\off+\u,\h+.34) circle(1.8pt);
 \foreach \u in {.0625,.4375} \draw[tealpaper,fill=white] (\off+\u,\h) circle(1.8pt);
 \foreach \u in {.125,.375} {
   \fill[copper] (\off+\u,\h+.34) circle (2.3pt);
   \fill[tealpaper] (\off+\u,\h) circle (2.3pt);
 }
 \node[anchor=east,copper,font=\sffamily\footnotesize] at (-.025,\h+.34) {Target};
 \node[anchor=east,tealpaper,font=\sffamily\footnotesize] at (-.025,\h) {12-gon};
 \node[anchor=west,ink] at (1.01,\h+.17) {$\ell=\i$};
}
\end{tikzpicture}%
}{The second digit for bases four and four. Shortening each open target interval by $1/16$ at each end preserves the sampled phases it contains. Filled dots mark exterior decisions.}

\newpage

\subsection*{The earlier construction with varying inradii}

There is also a direct realization with counts $k,N_2,\ldots,N_t$. It explains the role of scale in the construction. Start at $p(q)$ itself and keep the translated first digit. The previous distance bounds still hold with $\rho=1$. At a later digit use $N$ sides, phase $\ell/H+1/4$ and inradius $\cos B$ with $B=\pi/(2N)$. The exterior test is exactly (7). Boundary rays lie on the $k$-mesh. For the nearest angle $A$, we have $|A-B|\ge\pi/k$ and $B\ge\pi/k$, so the cosine gap is at least $2/k^2$, including a final base of two.

Keep the two rank phases, now with centres at zero. Put $\varepsilon=1/(8k^3)$ and $\Delta(z)=\varepsilon(2z/(m+1)-1)$. Use radii $a+\Delta(i)$ and formula (9) with $\rho=1$, $A_-=\Delta(u+1/2)$ and $A_+=\Delta(v+1/2)$. The displacement is at most $\varepsilon/f\le1/(8k^2)$. The rank facet gap is $4af^2$, so the same normals maximize. The tests are strict with margin at least $\varepsilon/(m+1)$ and give exactly the two exterior prefix lengths $u,v$. All inradii belong to $(0.9,1]$ because $N\ge4$, $a-\varepsilon>0.9$ and $1-a\ge1/(2k^2)$. The unit construction above gives the same number of words with a different choice of counts.

\subsection*{Fitting the cap}

A small construction will cover every fallback case. Divide the available labels into two groups as equally as possible. Use unit-inradius triangles with selected facets on $x=t$ or $y=t$, with outward normals along the positive coordinate axes and centres $(t-1,0)$ or $(0,t-1)$. Take distinct thresholds within each group in $(-0.01,0.01)$. In the square $(-0.02,0.02)^2$ all other normal projections are below $-1/2+0.05$. The two orders produce
\[
 T(n)=(\lfloor n/2\rfloor+1)(\lceil n/2\rceil+1)\ge n^2/4
\]
strict masks, by picking points in the open rectangles.

For $F_s$ put $X=\min(K^{1/s},n/s)$. If $X\ge4$, take $t=s$ and every base equal to $H=2\lfloor X/2\rfloor$. Then $X/2\le H\le X$, $k=H^s\le K$ and $k\ge\min(K,n^s)/(2s)^s$. Put $m=\lfloor(n-sH/2)/2\rfloor$, so $m+1\ge n/4$. If $X<4$, then $\min(K,n^s)\le(4s)^s$ and the triangles suffice. In particular,
\[
 F_s^{=}(n,K)\ge \frac{n^2\min(K,n^s)}{16(4s)^s}.
\]

This proves (4) by allowing $K$ to be sufficiently large for each $n$.

\lead{Two counts.} Write $n=4b+r$ with $0\le r\le3$. For $b\ge2$ take both bases $H=2b$ and $m=b+\lfloor r/2\rfloor$. The four values of $8H(m+1)-n^2$ in order of $r$ are
\[
 16b,\qquad 8b-1,\qquad 16b-4,\qquad 8b-9 .
\]

All are positive. Thus $H^2(m+1)^2\ge n^4/64$ with $k=4b^2\le n^2/4$. For $n=1,2,3$ the triangles give $2,4,6$. For $4\le n\le7$, bases four and four with $m=\lfloor(n-4)/2\rfloor$ give $16,16,64,64$. These last examples use 16 sides, so the preceding budget argument starts at eight.

One can meet the budget separately for $4\le n\le7$. For four and five use the triangle counts 9 and 12. For six and seven use bases four and two, giving 32 and 72 masks with at most eight sides. Below four the cap $n^2/4$ admits no polygon.

\lead{Prescribed multiplicities.} Reorder so that $b_1$ is largest. If $b_1\ge4$ and $K\ge2^{t+1}$, start at bases $(4,2,\ldots,2)$. Double a base whenever the product stays at most $K$ and the individual bounds $H_1\le b_1$, $H_j\le2b_j$ for $j>1$ still hold. At termination either $k>K/2$ or every base is above half its individual limit. Hence $k\ge\min(K,L)/2$. Take $m=\lfloor(b_1-H_1/2)/2\rfloor$. The first class contains the first digit and both ranks, and $m+1\ge b_1/4\ge n/(4t)$. All other digit costs fit. Complete the classes with distant labels.

Otherwise $\min(K,L)\le4^t$. Use only the largest class for the triangles and put the other classes far away with counts 4 through $t+2$. The feasibility assumption ensures room. The two cases give (3), for example with lower multiplier $1/(32t^2 4^t)$.

\section*{7\quad An absolute lower bound for every multiplicity list}
\pdfbookmark[1]{7. An absolute lower bound for every multiplicity list}{section7}

The constant in (3) depends on the number of classes. To prove the lower side of (2) with an absolute constant, call a class large if its size is at least three and write $B$ for the total number of labels in large classes. Then $D\le B\le3D$. We first describe how to prescribe phases independently in finitely many tests. There is no side cap in this section.

\subsection*{Lemma 7. Transferring a finite family of strict tests}

Use radians for $X$ and write $E(X)=(\cos X,\sin X)$. Index classes temporarily from zero. Fix a vector $a_i$ and a turn phase $\beta_i$ for each label. A test specifies $X,z$ and one turn phase $T_j$ per class. Its score for label $i$ in class $j$ is
\[
 L_i=z-a_i\cdot E(X)-\tfrac12\|T_j-\beta_i\|^2 . \tag{10}
\]

Any finite family of tests with no zero scores is realized, with positive meaning exterior, in one arrangement of unit-inradius polygons with the given classes.

\lead{Proof.} For an integer $M$ tending to infinity set $k=M^t$, $k_0=k$, $k_j=k+M^j$ for $1\le j<t$, and $h=2\pi/k$. These are distinct valid counts for $M\ge3$. Use centres $h^2a_i$ and grids of phase $\beta_i$ with $k_j$ sides.

For each test start at angle $X$. For $j=1,\ldots,t-1$ in increasing order, round to the nearest angle $y$ satisfying $M^j y/(2\pi)\equiv T_j-T_0$ modulo one. Finally round at frequency $k$ to phase $T_0$, giving $\theta$. A step at frequency $f$ costs at most $\pi/f$. Total displacement is at most $\pi/(M-1)$, and the sum of subsequent changes to any rounded phase is at most $1/(2(M-1))$ turns. Thus $k_j\theta/(2\pi)$ tends modulo one to $T_j$, also when there is just one class.

At $x=(1+h^2z)E(\theta)$ subtracting the centre changes the viewing angle by $O(h^2)$ and gives distance
\[
 1+h^2\bigl(z-a_i\cdot E(\theta)\bigr)+O(h^4).
\]

The nearest-normal angular distance divided by $h$ tends to $\|T_j-\beta_i\|$. Indeed $k/k_j\to1$, $k_jh^2\to0$ and distance to the nearest integer is continuous even at a tie. Multiply the distance from the centre by the cosine of the angular distance, subtract one and divide by $h^2$. Taylor expansion gives (10) in the limit. The finite set of strict scores has a positive minimum absolute value. A single sufficiently large $M$ works for all of them.

\subsection*{Lemma 8. Sweeping one interval length}

Give each label in a collection of classes the same vector $a$. Set $z-a\cdot E(X)=\ell^2/8$ with $0.36<\ell<0.64$. The exterior phases of a class are precisely its offsets $\beta_i$ inside the open circular interval of length $\ell$ centred at $T_j$. Write $P'$ for the product of twice the class sizes in this collection and $B'$ for its number of labels in large classes. There are choices of offsets and finitely many lengths and centres giving at least
\[
 P'(1+B'/20) \tag{11}
\]
distinct strict words.

\lead{Proof.} For a singleton use any offset and for a pair use $0,1/4$. For a triple start with circular gaps $0.29,0.28,0.43$. For size $b\ge4$ start equally spaced. Slightly perturb the large classes so that all directed differences between distinct offsets in the specified length range are different across the collection. This avoids finitely many proper affine equalities. Keep at most one gap above $0.36$ in each large class and all other gaps strictly below it.

\newpage

A directed difference in the length range is an event. There are at least $b^2/10$ events per large class. Before perturbation the triple gives $0.43$ and $0.57$. For $b\ge4$ each integer step in $[0.4b,0.6b]$ gives $b$ ordered pairs with room to perturb. The numbers of steps for sizes four through nine are $1,2,1,2,1,2$. For $b\ge10$ there are at least $0.2b-1\ge b/10$.

At a length between events the interval start has $2b$ distinct positions where an endpoint meets an offset. The open arcs between these positions give $2b$ distinct words. To see this for a proper nonempty block, cut the circle at an omitted offset. The allowed starts are the intersection of the gap just before the block with the gap just after it translated back by $\ell$. This is an interval. Empty and full can each use at most one gap, since both $\ell$ and $1-\ell$ exceed $0.36$. The singleton and pair satisfy the same conclusion directly. This gap condition is important. At offsets $0,0.1,0.5,0.6$ and length $0.37$ the empty word occurs twice, leaving only seven words on eight arcs.

Just above a directed difference, one can enclose the two defining offsets and the forward block between them. A proper such block could not occur earlier, since its span after cutting at an omitted offset would not fit. For a full block the excluded gap between the two extremes exceeds $0.36$ and is the unique largest gap. Again the event is the minimum span. Choose the new length sufficiently close to the event to include no additional offset and precede the next event.

Sample once before the first event and once just above each event. At each sample all class phases can be chosen independently. The new word in the event class combines with every current choice in every other class, and every such combination is new relative to the earlier samples. The count is at least
\[
 P'\left(1+\sum_{j:\ b_j\ge3}\frac{b_j^2/10}{2b_j}\right)=P'(1+B'/20),
\]
where the sum is over this collection. All samples and endpoints can be chosen with strict inequalities.

\subsection*{Combining the classes}

If $B=0$, a length of $1/2$ suffices for all $P$ words. Otherwise, suppose no class exceeds $2B/3$. Split the large classes into two collections each containing at least $B/3$ of their labels. Take one class in $[B/3,2B/3]$ alone if possible, or accumulate smaller ones until reaching $B/3$. Assign small classes arbitrarily. For the two collections use $a=(0,0)$ and $a=(0,1)$ respectively. Realize any two sampled lengths by setting
\[
 z=\ell_1^2/8,\qquad \sin X=(\ell_1^2-\ell_2^2)/8.
\]

The right side has magnitude less than one. Lemmas 7 and 8 give at least $P(1+B/60)^2\ge P(1+D)^2/3600$ words.

If one class has size $b>2B/3$, put it first in Lemma 6. For $b\ge4$ take $m=\lfloor b/3\rfloor$, $h=b-2m$. For $b=3$ take $m=0,h=2$. Use first base $2h$ and all other bases $2b_j$. The first class uses at most $b$ labels and $h\ge2$. The construction gives
\[
 k(m+1)^2=P\,\frac{h(m+1)^2}{b}\ge P\,\frac{b^2}{27}.
\]

For $b\ge4$ use $h\ge b/3$ and $m+1>b/3$. For $b=3$ the factor is $2/3$. Since $b>2D/3$ and $D\ge1$, this exceeds $P(1+D)^2/3600$. Padding completes (2).

\newpage

\subsection*{Allowing the number of classes to grow}

As a consequence of (2), take $p=\min(n,s)$, write $n=pq+r$ with $0\le r<p$, and set $D_0=\max(n-2p,0)$. With absolute comparison constants,
\[
 F_s^{=}(n)\asymp F_s(n)\asymp
 (1+D_0)^2(2q)^{p-r}(2q+2)^r . \tag{12}
\]

Indeed split off singletons until there are $p$ parts, then move a unit from a largest to a smallest part whenever they differ by at least two. The product $P$ never decreases and $D$ never increases. Each unit drop in $D$ multiplies $P$ by at least $2(b-1)/b\ge4/3$, from a donor of size $b\ge3$. The balanced list has $D=D_0$. With $d=D-D_0$ the original value of $P(1+D)^2$ divided by the balanced value is at most $(1+d)^2(3/4)^d$, bounded by nine by consecutive ratios. The lower bound uses the balanced list itself.

\section*{Contributions and sources}
\pdfbookmark[1]{Contributions and sources}{section8}

\begingroup\small
Joshua Wicoff, Independent Researcher, directed the research, set the questions and specified verification goals. AI systems contributed to mathematical development, adversarial checking, computation and drafting. OpenAI GPT models developed and revised the proofs, searched and checked the literature, tested possible counterexamples, wrote and ran the verification code, and prepared the manuscript, figures and supplement. The preprint has had no human peer review.

Earlier work on one count supplied the annular geometry. A two-count pilot informed the constructions. Attribution of its individual formulas remains uncertain. The proof here stands independently of the pilot. The equal-inradius analysis supplied first contact, the correction for unequal groups, phase transfer and the sweep. Further analysis refined the relative lists, the component bound and the absolute constants, and gave an alternative dominant-class proof.

The variable-inradius analysis supplied adaptive cuts, direction bounds across scales and the varying-radius construction. Its review yielded the matching-sign example and unequal digit bases. Lemma 6 uses complementary counts and translated ranks to realize the same guarantee at unit inradius, including the dominant-class case.

The crossing and homothet attributions to Grünbaum are indirect [1, 2]. General bounds for realizable sign conditions \href{https://www.math.purdue.edu/~sbasu/combinatorica_final.pdf}{[7]} require control of the number and degrees of the polynomials. Sections 2--4 obtain that control independently of the numerical side counts. A limited search covering dual shatter functions, independent families, Venn diagrams and convex codes found related bounds (Section 1). Priority remains open.

\lead{Reproduction.} The \href{\study}{Open Inquiry supplement} includes the source, both drawings and finite tests. The paper and figures are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and the original code under MIT.\par\endgroup

\section*{References}
\pdfbookmark[1]{References}{section9}

\bibitemline{1}{J. Pach and D. Pálvölgyi.}{\href{https://arxiv.org/pdf/1310.6900}{Unsplittable coverings in the plane.}}{arXiv 1310.6900v4 (2015), \S\,8, especially the discussion before Corollary 8.3.}

\bibitemline{2}{J. Carroll, F. Ruskey and M. Weston.}{\href{https://arxiv.org/abs/cs/0512001v1}{Which n-Venn diagrams can be drawn with convex k-gons?}}{arXiv cs/0512001v1 (2005), introduction and Lemma 1.1.}

\bibitemline{3}{A. Kharazishvili and T. Tetunashvili.}{\href{https://rmi.tsu.ge/proceedings/volumes/pdf/r146-1.pdf}{Combinatorial properties of families of sets and Euler-Venn diagrams.}}{Proceedings of A. Razmadze Mathematical Institute 146 (2008), 115--119.}

\bibitemline{4}{B. Bukh and R. A. Jeffs.}{\href{https://arxiv.org/pdf/2207.06290}{Planar convex codes are decidable.}}{arXiv 2207.06290v2 (2022), Theorem 2.}

\bibitemline{5}{J. M. Díaz-Báñez, R. Fabila-Monroy, P. Pérez-Lantero and I. Ventura.}{\href{https://arxiv.org/abs/1211.2020v2}{New results on the coarseness of bicolored point sets.}}{arXiv 1211.2020v2 (2013), Lemma 6.}

\bibitemline{6}{M. Sharir, A. Sheffer and J. Zahl.}{\href{https://www.cs.tau.ac.il/~michas/socg61-Sharir.pdf}{Improved bounds for incidences between points and circles.}}{Proceedings of the 29th Symposium on Computational Geometry (2013), Theorem 2.3.}

\bibitemline{7}{S. Basu, R. Pollack and M.-F. Roy.}{\href{https://www.math.purdue.edu/~sbasu/combinatorica_final.pdf}{An asymptotically tight bound on the number of semi-algebraically connected components of realizable sign conditions.}}{arXiv math/0603256v3 (2009), Theorem 5.1.}

\end{document}